\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A Counterexample to Erdos Problem 1068},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
  pdfsubject={Infinite graphs, chromatic number, and vertex connectivity},
  pdfkeywords={Erdos problem 1068, infinite graph, chromatic number, finite separator}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\cont}{\mathfrak c}
\newcommand{\height}{\operatorname{ht}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\fcat}{\mathbin{{}^\frown}}

\title[A counterexample to Erd\H{o}s problem 1068]{A counterexample to Erd\H{o}s problem 1068}
\author[W. Howe, G. Huffman, J. Kohlmeyer, and L. Kruer]{Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer}
\date{November 11, 2026}
\thanks{All four authors contributed equally. The authors acknowledge assistance from OpenAI's AI systems in the development, checking, and exposition of the proof.}

\begin{document}

\begin{abstract}
We construct in ZFC a simple graph on $2^{\aleph_0}$ vertices with chromatic
number $\aleph_1$ such that every infinite induced subgraph is disconnected
by deleting finitely many vertices. Consequently, the graph contains no
infinitely vertex-connected subgraph, giving a negative answer to the
unrestricted formulation of Erd\H{o}s problem 1068. The construction uses
independent vertex sets indexed by a tree of countable sequences. Stabilization
of the colors occurring above a node and a recursive choice of a vertex rule
out countable colorings. Finite initial histories determine finite separators,
which exclude all infinite candidates for the required connectivity.
\end{abstract}

\maketitle
\raggedbottom

\section{Introduction}

All graphs considered here are simple and undirected, and all paths are finite.
For a graph $H$ and
$S\subseteq V(H)$, write $H-S=H[V(H)\setminus S]$. A graph is connected when
each pair of vertices is joined by a finite path. An infinite graph $H$ is
\emph{infinitely vertex-connected} if $H-S$ is connected for every finite
$S\subseteq V(H)$.

Erd\H{o}s problem 1068 asks whether every graph of chromatic number $\aleph_1$
contains a countable infinitely vertex-connected subgraph \cite{erdos1068}.
We prove the following stronger negative statement.

\begin{theorem}\label{thm:main}
There is a graph $G$ such that
\[
  |V(G)|=2^{\aleph_0},\qquad \chi(G)=\aleph_1,
\]
and, for every infinite $W\subseteq V(G)$, there is a finite $S\subseteq W$
for which $G[W\setminus S]$ is disconnected.
\end{theorem}

The path formulation of infinite connectivity leads to the same obstruction
needed here. We record the implication explicitly.

\begin{lemma}\label{lem:paths}
Suppose that $H$ has at least two vertices and that every two distinct vertices
of $H$ are joined by infinitely many distinct simple paths with pairwise
disjoint interiors. Then $H$ is infinite and $H-S$ is connected for every
finite $S\subseteq V(H)$.
\end{lemma}

\begin{proof}
A finite graph has only finitely many simple paths between any fixed pair
of vertices, so $H$ is infinite. Fix a finite set $S$ and distinct vertices
$u,v\in V(H)\setminus S$. In a family of internally disjoint $u$--$v$ paths,
each vertex of $S$ lies on at most one path, since neither endpoint belongs
to $S$. Thus at most $|S|$ paths meet $S$. A remaining path joins $u$ to $v$
in $H-S$.
\end{proof}

Our construction and proof use only ZFC. We write $\N=\{0,1,2,\ldots\}$,
let $\omega_1$ be the first uncountable ordinal, and put
$\cont=2^{\aleph_0}$.

\section{The graph}

Let
\[
  A=\{0,1\}^{\N},\qquad
  L=A^{<\omega}=\bigcup_{n<\omega}A^n,\qquad
  T=\bigcup_{\alpha<\omega_1}L^\alpha.
\]
Thus an element of $L$ is a finite word whose letters belong to $A$, and a
node $t\in T$ is a sequence of such words with countable ordinal length.
Write $\height(t)$ for its length. Order $T$ by extension, denoted by $\preceq$.
The empty sequence is the root. For finite words, and for their relation to
an infinite sequence in $A^{\N}$, write $\sqsubseteq$ for the initial-segment
relation. If $s\in L$, then $t\fcat\langle s\rangle$ is an immediate successor
of $t$.

At each node $t$ place the vertex set
\[
  B_t=\{(t,b):b\in A^{\N}\}.
\]
The sets $B_t$ are pairwise disjoint. Set
\[
  V=\bigcup_{t\in T}B_t,
  \qquad
  C(t)=\bigcup_{t\preceq u}B_u,
  \qquad
  C(t,s)=C\bigl(t\fcat\langle s\rangle\bigr).
\]
We call $C(t)$ the cone above $t$, and $C(t,s)$ a child cone of $t$.
The word $s$ forms a single entry of the node $t\fcat\langle s\rangle$.
In particular, distinct words label disjoint child cones, including when
one word is an initial segment of the other. We have the disjoint partition
\begin{equation}\label{eq:partition}
  C(t)=B_t\ \dot\cup\ \mathop{\dot\bigcup}_{s\in L}C(t,s).
\end{equation}

\begin{lemma}\label{lem:cardinality}
The sets $V$, $C(t)$, and $C(t,s)$ all have cardinality $\cont$.
\end{lemma}

\begin{proof}
We have $|A|=|L|=|A^{\N}|=\cont$. For every countable ordinal $\alpha$,
\[
  |L^\alpha|\leq \cont^{\aleph_0}
    =\bigl(2^{\aleph_0}\bigr)^{\aleph_0}=\cont.
\]
There are $\aleph_1\leq\cont$ possible lengths. Hence $|T|\leq\cont$ and
$|V|\leq\cont\cdot\cont=\cont$. Every $B_t$ has cardinality $\cont$, so
equality holds. Each cone contains a whole vertex set $B_u$ and is contained
in $V$, giving the remaining equalities.
\end{proof}

By the axiom of choice, fix, simultaneously for every $t\in T$ and $s\in L$,
a bijection
\begin{equation}\label{eq:phi}
  \phi_{t,s}:A\longrightarrow C(t,s).
\end{equation}
These maps are chosen from the already specified vertex sets.
Define the graph $G$ on $V$ by the edge set
\begin{equation}\label{eq:edges}
  E(G)=
  \left\{
    \left\{(t,b),\phi_{t,b\res n}\bigl(b(n)\bigr)\right\}
    :t\in T,\ b\in A^{\N},\ n\in\N
  \right\}.
\end{equation}
Here $b\res n$ is the word consisting of the first $n$ entries of $b$.
Every displayed edge joins $B_t$ to a strict descendant of $t$, so its
endpoints are distinct.

\begin{lemma}\label{lem:incidence}
The graph $G$ has the following properties.
\begin{enumerate}
\item If an edge joins $B_t$ to $B_u$, then $t$ and $u$ are distinct
      comparable nodes.
\item Distinct child cones of a node have no edges between them.
\item For $v=(t,b)$, its neighbors in $C(t)\setminus B_t$ are precisely
\[
  \phi_{t,b\res n}\bigl(b(n)\bigr),\qquad n\in\N.
\]
      Consequently, $v$ has at most one neighbor in each child cone of $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first assertion follows from the range in \eqref{eq:phi} and the
definition \eqref{eq:edges}. Nodes in distinct child cones are incomparable,
which proves the second assertion. If an edge from $(t,b)$ has its other
endpoint at greater height, then $(t,b)$ is the lower endpoint in
\eqref{eq:edges}. This proves the displayed description of its upper
neighbors. The words $b\res n$ have distinct lengths and therefore label
distinct child cones, proving the last assertion.
\end{proof}

\section{The chromatic number}

The function $(t,b)\mapsto\height(t)$ is a proper coloring by $\omega_1$, by
Lemma~\ref{lem:incidence}. Thus $\chi(G)\leq\aleph_1$. To obtain equality,
we show that every function $f:V\to\N$ assigns the same color to the
endpoints of some edge.

For a fixed $f:V\to\N$, put
\[
  P(t)=f[C(t)]\subseteq\N.
\]
Each $P(t)$ is nonempty, and $t\preceq u$ implies $P(u)\subseteq P(t)$.

\begin{lemma}\label{lem:stabilization}
There is a node $t_*\in T$ such that
\begin{equation}\label{eq:stable}
  P(u)=P(t_*)\qquad\text{for every }u\succeq t_*.
\end{equation}
\end{lemma}

\begin{proof}
Starting with the root $t_0$, construct nodes $t_n$ recursively. At stage
$n$, if there is an extension $u\succeq t_n$ with $n\notin P(u)$, choose
one and set $t_{n+1}=u$. If there is no such extension, set $t_{n+1}=t_n$.
The nodes form an increasing sequence. Their union
\[
  t_*=\bigcup_{n<\omega}t_n
\]
is a node of $T$, since its domain is the supremum of countably many
countable ordinals and is therefore countable.

Let $u\succeq t_*$. Monotonicity gives $P(u)\subseteq P(t_*)$. Conversely,
suppose that $n\in P(t_*)$. Color $n$ was not removed at stage $n$, since
removal would imply $n\notin P(t_{n+1})$ and hence $n\notin P(t_*)$.
Therefore every extension of $t_n$ has color $n$ in its cone. As
$u\succeq t_*\succeq t_n$, we have $n\in P(u)$.
\end{proof}

\begin{proposition}\label{prop:chromatic}
The graph $G$ has chromatic number $\aleph_1$.
\end{proposition}

\begin{proof}
Suppose that $f:V\to\N$ is a proper coloring, and take $t_*$ as in
Lemma~\ref{lem:stabilization}. Choose a sequence $(k_n)_{n\in\N}$ whose
range is $P(t_*)$. If this set is finite, repeat its elements.

We construct $b\in A^{\N}$ recursively. Once $b\res n$ is known,
\eqref{eq:stable} applied to $t_*\fcat\langle b\res n\rangle$ gives a
vertex $w_n\in C(t_*,b\res n)$ with $f(w_n)=k_n$. Define
\[
  b(n)=\phi_{t_*,b\res n}^{-1}(w_n).
\]
The resulting vertex $v=(t_*,b)$ belongs to $C(t_*)$, so $f(v)\in P(t_*)$.
Choose $m$ with $k_m=f(v)$. By construction,
\[
  \{v,w_m\}\in E(G)
  \quad\text{and}\quad
  f(w_m)=k_m=f(v),
\]
contradicting properness. Hence $G$ has no countable proper coloring.
Together with the height coloring, this gives $\chi(G)=\aleph_1$.
\end{proof}

\section{Finite separators inside a cone}

Fix $t\in T$ and a nonempty word $p\in L$ of length $k$. Define
\begin{align}
  D(t,p)
    &=\{(t,b):p\sqsubseteq b\}
       \ \cup\!\bigcup_{\substack{s\in L\\p\sqsubseteq s}}C(t,s),
       \label{eq:region}\\
  F(t,p)
    &=\left\{\phi_{t,p\res j}\bigl(p(j)\bigr):0\leq j<k\right\}.
       \label{eq:boundary}
\end{align}
For $D\subseteq C(t)$, its external vertex boundary in $G[C(t)]$ is
\[
  \partial_{C(t)}D
   =\{y\in C(t)\setminus D:
        \text{some }x\in D\text{ is adjacent to }y\}.
\]

\begin{samepage}
\begin{lemma}\label{lem:boundary}
For the sets in \eqref{eq:region} and \eqref{eq:boundary},
\[
  \partial_{C(t)}D(t,p)\subseteq F(t,p),\qquad
  F(t,p)\cap\bigl(D(t,p)\cup B_t\bigr)=\varnothing,
  \qquad |F(t,p)|=k.
\]
\end{lemma}

\begin{proof}
For $j<k$, the vertex $\phi_{t,p\res j}(p(j))$ lies in the child cone
$C(t,p\res j)$. Its label has length less than $k$, so this cone is
disjoint from every child cone whose label extends $p$. It also misses
$B_t$. The labels $p\res j$ are distinct, and therefore the $k$ displayed
vertices are distinct. This proves the disjointness and cardinality claims.

Suppose that $x\in D(t,p)$ is adjacent to $y\in C(t)\setminus D(t,p)$.
First consider $x=(t,b)$ with $p\sqsubseteq b$. By
Lemma~\ref{lem:incidence},
\[
  y=\phi_{t,b\res n}\bigl(b(n)\bigr)
\]
for some $n$. If $n\geq k$, the word $b\res n$ extends $p$, putting
$y$ in $D(t,p)$. Hence $n<k$, and $b\res n=p\res n$ and $b(n)=p(n)$.
Thus $y\in F(t,p)$.

It remains to consider $x\in C(t,s)$ for a word $s$ extending $p$.
The vertex $y$ lies outside this child cone. Distinct child cones have no
edges between them, so the partition \eqref{eq:partition} implies that
$y\in B_t$. Write $y=(t,b)$. An edge from this vertex into $C(t,s)$
requires $s=b\res n$ for some $n$, by Lemma~\ref{lem:incidence}. It follows
that $p\sqsubseteq s\sqsubseteq b$, placing $y$ in $D(t,p)$, a
contradiction. This accounts for every possible boundary edge.
\end{proof}
\end{samepage}

\begin{corollary}\label{cor:samebag}
Any two distinct vertices of $B_t$ can be separated in $G[C(t)]$ by a
finite vertex set that avoids both vertices.
\end{corollary}

\begin{proof}
Let $(t,b)$ and $(t,b')$ be distinct. Choose $j$ with $b(j)\ne b'(j)$,
and set $p=b\res(j+1)$. Then
\[
  (t,b)\in D(t,p),\qquad
  (t,b')\notin D(t,p)\cup F(t,p).
\]
The set $F(t,p)$ also avoids $(t,b)$. By Lemma~\ref{lem:boundary},
no path in $G[C(t)]-F(t,p)$ can leave $D(t,p)$, proving the assertion.
\end{proof}

\section{Excluding infinitely connected subgraphs}

\begin{lemma}\label{lem:minimum}
Let $W\subseteq V$ be nonempty, and suppose that $G[W]$ is connected.
If $B_t\cap W\ne\varnothing$ and $\height(t)$ is minimum among the heights
of nodes whose vertex sets meet $W$, then $W\subseteq C(t)$.
\end{lemma}

\begin{proof}
Choose $v\in B_t\cap W$. We show that every finite path in $G[W]$
starting at $v$ stays in $C(t)$. Suppose that a vertex on the path lies
in $B_u$ with $t\preceq u$, and the next vertex lies in $B_w$.
The nodes $u$ and $w$ are comparable, by Lemma~\ref{lem:incidence}.
If $u\preceq w$, then $t\preceq w$. If $w\preceq u$, then $w$ and $t$
are both initial segments of $u$. Minimality of $\height(t)$ gives
$\height(w)\geq\height(t)$, so again $t\preceq w$. Induction along the path
proves the claim. Connectedness now gives $W\subseteq C(t)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:cardinality} gives $|V(G)|=\cont$, and
Proposition~\ref{prop:chromatic} gives $\chi(G)=\aleph_1$.

Suppose, towards a contradiction, that $W\subseteq V$ is infinite and
$H=G[W]$ remains connected after every finite vertex deletion. Choose a
node $t$ of minimum height with $B_t\cap W\ne\varnothing$.
Lemma~\ref{lem:minimum} gives $W\subseteq C(t)$.

There is exactly one vertex of $W$ in $B_t$. Indeed, if there were two,
Corollary~\ref{cor:samebag} would supply a finite separator $F(t,p)$
avoiding both. Deleting $F(t,p)\cap W$ from $H$ would still separate
them, since every remaining path in $H$ is a path in
$G[C(t)]-F(t,p)$. This contradicts the assumed connectivity.
Write $B_t\cap W=\{v\}$.

The graph $H-\{v\}$ is connected and infinite. Its vertices lie in the
child cones of $t$, by \eqref{eq:partition}. Since distinct child cones
have no edges between them, all of $W\setminus\{v\}$ lies in a single
child cone $C(t,s)$. Lemma~\ref{lem:incidence} now shows that $v$ has at
most one neighbor in $H$.

Let $S$ be the set of neighbors of $v$ in $H$. This set is finite and
does not contain $v$. In $H-S$, the vertex $v$ is isolated, while infinitely
many other vertices remain. Thus $H-S$ is disconnected, giving the final
contradiction.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:answer}
There is a graph of chromatic number $\aleph_1$ with no infinitely
vertex-connected subgraph. In particular, it has no countable subgraph
of the kind required in Erd\H{o}s problem 1068. The same conclusion holds
for the path formulation on graphs with at least two vertices, requiring
infinitely many internally vertex-disjoint paths between every two
distinct vertices.
\end{corollary}

\begin{proof}
Let $G$ be the graph in Theorem~\ref{thm:main}. If a subgraph $H$ on an
infinite vertex set $W$ remains connected after every finite deletion,
then $G[W]$ has the same property, since it contains every edge of $H$.
This contradicts the theorem. The path formulation implies the
finite-deletion property by Lemma~\ref{lem:paths}.
\end{proof}
\end{samepage}

\bigskip
\begingroup\small
\noindent\textsc{Will Howe}\par
\noindent\textit{Email address:} \href{mailto:howew@purdue.edu}{\texttt{howew@purdue.edu}}\par\smallskip
\noindent\textsc{Grant Huffman}\par
\noindent\textit{Email address:} \href{mailto:huffma97@purdue.edu}{\texttt{huffma97@purdue.edu}}\par\smallskip
\noindent\textsc{Jensen Kohlmeyer}\par
\noindent\textit{Email address:} \href{mailto:jenwin@purdue.edu}{\texttt{jenwin@purdue.edu}}\par\smallskip
\noindent\textsc{Liam Kruer}\par
\noindent\textit{Email address:} \href{mailto:kruerl@purdue.edu}{\texttt{kruerl@purdue.edu}}
\par\endgroup

\end{document}